\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.7in,centering,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Sone}{\mathbb S^1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\HH}{\mathcal H_\beta}
\newcommand{\UU}{\mathcal U}
\newcommand{\EE}{\mathcal E}
\newcommand{\ds}{\,ds}
\newcommand{\da}{\,d\theta}
\DeclareMathOperator{\diam}{diam}
\title[Convergence and extinction of nonlocal curve flows]
{Convergence and extinction of a family\\ of nonlocal curve flows}
\author{Xinjie Jiang}
\author{Yan Shu}
\hypersetup{pdfauthor={Xinjie Jiang and Yan Shu}}
\subjclass[2020]{53E10, 35K55}
\keywords{Nonlocal curve flow, isoperimetric deficit}

\begin{document}

\begin{abstract}
A one-parameter family of nonlocal curvature flows of convex plane
curves is studied. Up to a change of time variable, these are the
negative $L^2(ds)$ gradient flows of the functionals $(L^2-4\pi A)/A^\lambda$,
$\lambda\in\R$, where $L$ denotes the length and $A$ the enclosed area.
For smooth strictly convex closed initial curves, global existence and
smooth convergence to a circle of positive radius are proved for
$\lambda\ge0$. When $\lambda<0$, the curve either converges to such a
circle or shrinks to a point in finite time. Sufficient conditions are
given for each alternative. In the case of finite-time extinction,
the curve cannot become asymptotically circular. For each $\lambda<0$,
a noncircular homothetically shrinking solution is constructed, and
both alternatives are realized by initial curves with the same length
and enclosed area.
\end{abstract}

\maketitle

\section{Introduction}

Let $X$ be a smooth strictly convex closed plane curve of length $L$
enclosing an area $A$. We denote by $\kappa$ its curvature and by $N$
its inward unit normal. Under the curve-shortening flow $X_t=\kappa N$,
the area decreases at the constant rate $2\pi$. Gage and Hamilton
\cite{GH} proved that the curve remains convex and shrinks to a round
point. Grayson \cite{Grayson} subsequently proved that every smooth
embedded closed plane curve becomes convex under this flow. For an
account of the curve-shortening problem, see Chou and Zhu \cite{CZ}.

Subtracting the average curvature $2\pi/L$ from the inward speed
keeps the enclosed area fixed. This gives Gage's area-preserving
flow \cite{GageAP}
\[
 X_t=\left(\kappa-\frac{2\pi}{L}\right)N.
\]
For a smooth strictly convex initial curve the solution exists for
all time and converges smoothly to a circle. Gao and Pan \cite{GPstar}
proved that a centrally symmetric star-shaped curve becomes convex
in finite time under this flow and subsequently converges to a circle.

More generally, if the inward speed is $F(\kappa)$ minus its
average with respect to $ds$, the enclosed area is preserved.
Subtracting the average with respect to $\kappa\ds$ gives a
length-preserving flow. For positive integral powers of the curvature, the
area-preserving flow was studied by Mao, Pan and Y.~Wang \cite{MPW}.
Tsai and \mbox{X.-L.~Wang} \cite{TWpower} proved long-time existence
and smooth convergence to a circle for both flows when
$F(\kappa)=\kappa^\alpha$, $\alpha>0$. For more general speeds,
sufficient conditions on $F$ for long-time existence and convergence
were given
by Gao, Hao and Pan \cite{GHP} in the area-preserving case and
by Gao and Pan \cite{GPlength} in the length-preserving case.

The length-preserving flow of Pan and J.~Yang \cite{PJu}, with
inward speed $L/(2\pi)-1/\kappa$, corresponds to $F(\kappa)=-1/\kappa$.
For inverse powers $F(\kappa)=-\kappa^{-\alpha}$, $\alpha>0$, Gao,
Pan and Tsai \cite{GPTlength,GPTarea} proved that under either
constraint every global smooth solution converges smoothly to a circle.
For locally constrained inverse curvature flows preserving area or
length, see Y.~Yang, Zhao and Zhang \cite{YZZ} and Hao and Y.~Yang
\cite{HY}, respectively.

A different choice of the nonlocal term allows both length and area
to vary. Jiang and Pan \cite{JP} studied the flow
\[
 X_t=\left(\kappa-\frac{L}{2A}\right)N.
\]
Unless the curve is a circle, its length decreases and its area
increases. The solution exists for all time and converges smoothly
to a circle. Gao, Pan and Shi \cite{GPS} obtained the same
monotonicity and convergence properties for the logarithmic speed
$\log(\kappa\sqrt{A/\pi})$.

Area-preserving flows and the gradient flow of the isoperimetric
ratio have also been studied in the anisotropic setting. Pan and Y.~Yang
\cite{PY} used an area-preserving flow to deform a convex curve into
a homothetic copy of a prescribed centrally symmetric strictly convex
curve. Li and Wang \cite{LW} proved smooth convergence, up to a
homothety, to the boundary of the Wulff shape under the gradient flow
of the anisoperimetric ratio. Ye and Wang \cite{YW} extended this
study to speeds involving powers of the anisotropic curvature.

Our starting point is the following observation of Lin and Tsai \cite{LT}. Denote the isoperimetric deficit and the
isoperimetric ratio by
\[
 E=L^2-4\pi A,\qquad I=\frac{L^2}{4\pi A},
\]
respectively. Up to a change of time variable, Gage's flow is the
negative $L^2(ds)$ gradient flow of $E$, and the flow of Jiang and
Pan is that of $I$. Since $E/A=4\pi(I-1)$, it is natural to consider
the one-parameter family of functionals
\[
 \mathcal F_\lambda(X)=\frac{E}{A^\lambda},\qquad \lambda\in\R.
\]
For a variation with normal velocity $\varphi N$ the first variation
formulas are
\[
 \delta L=-\int_X\kappa\varphi\ds,\qquad
 \delta A=-\int_X\varphi\ds .
\]
It follows that
\[
 \delta\mathcal F_\lambda[\varphi N]
 =-\frac{2L}{A^\lambda}\int_X
 \left(\kappa-\frac{2\pi}{L}-\lambda\frac{E}{2AL}\right)\varphi\ds .
\]
Absorbing the positive factor $2L/A^\lambda$ into the time variable
leads to the initial value problem
\begin{equation}\label{flow}
 \begin{cases}
 \displaystyle X_t=\left(\kappa-\frac{2\pi}{L}
                  -\lambda\frac{E}{2AL}\right)N,\\[5pt]
 X(\cdot,0)=X_0.
 \end{cases}
\end{equation}
All statements about the time of existence refer to the time variable
in \eqref{flow}. For $\lambda=0$ we recover Gage's flow and for
$\lambda=1$ the flow of Jiang and Pan. Every circle is stationary
for every $\lambda$.

The two normal vector fields $(\kappa-2\pi/L)N$ and $N$ are orthogonal
in $L^2(ds)$, since the total curvature is $2\pi$.
Thus the gradients of $E$ and $A$ are orthogonal. In particular,
adding a spatially constant term to the normal speed does not
affect the first variation of $E$ \cite{LT}. For \eqref{flow} the
first variation formulas give
\begin{equation}\label{rates}
 A'=\frac{\lambda E}{2A},\qquad
 E'=-2L\int_X\left(\kappa-\frac{2\pi}{L}\right)^2\ds .
\end{equation}
Thus the deficit is nonincreasing for all $\lambda$, whereas the area
of a noncircular curve increases for $\lambda>0$ and decreases for
$\lambda<0$. In the latter case one may ask whether the area can tend to zero
and, if so, how the curve degenerates.

By a smooth strictly convex closed curve we mean a smooth embedding
of $\Sone$ in $\R^2$ with positive curvature, oriented counterclockwise.
Convergence of curves will be understood in the parametrization by
the outer normal angle.

\begin{theorem}\label{thm:alternative}
Let $X_0$ be a smooth strictly convex closed plane curve and let
$\lambda\in\R$. Problem \eqref{flow} has a unique smooth solution on a
maximal time interval $[0,T)$, and the curve remains strictly convex.
\begin{itemize}
\item[\rm (i)] If $\lambda\ge0$, then $T=\infty$ and the curve converges
smoothly to a circle of positive radius.
\item[\rm (ii)] If $\lambda<0$, then either the same conclusion holds or
$T<\infty$ and the curve shrinks to a point as $t\uparrow T$.
\end{itemize}
In the case of convergence to a circle, the convergence is exponential
in every $C^m$ norm without rescaling.
\end{theorem}

For immersed locally convex curves, Sesum, Tsai and Wang \cite{STW}
gave sufficient conditions for finite-time singularity formation or
convergence to a multiply covered circle under area- and
length-preserving curvature flows. For \eqref{flow} with $\lambda<0$,
both alternatives in Theorem~\ref{thm:alternative} occur even among
ellipses. We next give conditions on the initial curve which
ensure one or the other.

Write $\lambda=-\beta$, where $\beta>0$. By \eqref{rates},
\[
 A(t)^2=A(0)^2-\beta\int_0^t E(u)\,du.
\]
To bound the area from below, we use Gage's inequality to compare
the rate of decrease of $A$ with that of $E$.
To obtain a sufficient condition for extinction, we introduce
a monotone quantity invariant under dilations. Let $\theta$ be
the outer normal angle, $\rho=1/\kappa$ the radius of curvature and
$R=L/(2\pi)$ its average with respect to $\theta$. Set
\begin{equation}\label{entropy}
 \HH(X)=\frac{1}{2\pi}\int_0^{2\pi}\log\frac{\rho}{R}\da
           +\frac{\beta}{2}\bigl(I-1-\log I\bigr).
\end{equation}
We shall see that $\HH$ is nondecreasing along the flow and vanishes
on circles.

\begin{theorem}\label{thm:criteria}
Let $\lambda=-\beta<0$ and let $X_0$ be as in
Theorem~\ref{thm:alternative}.
\begin{itemize}
\item[\rm (i)] If $I(X_0)\le 1+1/\beta$, the curve converges smoothly
to a circle of positive radius as $t\to\infty$.
\item[\rm (ii)] If $X_0$ is not a circle and $\HH(X_0)\ge0$, the curve
shrinks to a point in finite time.
\end{itemize}
In particular, ellipses with axis ratio sufficiently close to one
converge to circles, whereas ellipses with sufficiently large axis ratio
shrink to points. Each alternative holds on a nonempty open set of
initial curves in the $C^\infty$ topology.
\end{theorem}

Now suppose that $\lambda=-\beta<0$ and $T<\infty$. Applying
Theorem~\ref{thm:criteria}\,\textup{(i)} with $X(t)$ as initial curve gives
\[
 I(t)>1+\frac{1}{\beta}\qquad (0\le t<T).
\]
Thus no sequence of curves $X(t_j)$, $t_j\uparrow T$, can converge
after translations and dilations to a circle of positive radius,
even in the Hausdorff metric. Indeed, with the center of the limiting
circle as origin, the support functions $h_j$ of the transformed curves
would converge uniformly to its radius $r$. By \eqref{LA}, their
lengths $L_j$ and areas $A_j$ would satisfy
$L_j\to2\pi r$ and $|2A_j-rL_j|\le L_j\norm{h_j-r}_\infty\to0$.
Thus $A_j\to\pi r^2$, contradicting the above bound since $I$ is
invariant under translations and dilations.

It is therefore natural to ask whether a noncircular curve can
shrink homothetically under \eqref{flow}. For the classical
curve-shortening flow, the circle is the only embedded closed
homothetically shrinking curve \cite{AL,GH}. A related problem is
to prescribe the rate of decrease $b>0$ of the enclosed area by
taking the inward speed to be $\kappa-(2\pi-b)/L$. Dallaston and
McCue \cite{DM} studied the possible extinction profiles by formal
asymptotic analysis and numerical computation. Fang, Pan and Y.~Yang
\cite{FPY} obtained a curvature bound by the distance comparison
method of Andrews and Bryan. Tsai and Wang \cite{TW} proved the
existence of noncircular homothetically shrinking solutions for
sufficiently large rates of decrease.

Along a homothetically shrinking solution of \eqref{flow}, $I$ is
constant, so the two equations agree when $b=2\pi\beta(I-1)$.
Sugai \cite{Sugai,SugaiCorr} constructed branches of noncircular
self-similar solutions bifurcating from circles in the problem
with prescribed area loss. Along the branch with twofold symmetry, $b\to6\pi$
and $I\to1$ at the bifurcation point. Hence $b/[2\pi(I-1)]$ tends
to infinity and, by continuity, takes every sufficiently large
value. This gives homothetically shrinking solutions of \eqref{flow}
for all sufficiently large $\beta$. We show that such solutions
exist for every $\beta>0$.

\begin{theorem}\label{thm:shrink}
For every $\lambda<0$, \eqref{flow} admits a noncircular, centrally
symmetric, smooth strictly convex homothetically shrinking solution.
\end{theorem}

Theorem~\ref{thm:criteria} gives sufficient conditions for each
alternative. Can one characterize finite-time extinction in terms of
the initial length and area alone? These two
quantities determine the initial value of $\mathcal F_\lambda$,
the nonlocal term in \eqref{flow} and the initial rate of change
of area. By \eqref{rates}, the rate of decrease of $E$ also depends
on the distribution of curvature. Our last theorem shows that
arbitrarily small smooth perturbations preserving length and area
can change the limiting behavior of the solution.

\begin{theorem}\label{thm:same}
For every $\lambda<0$, there exist a smooth strictly convex closed
curve $X_*$ and a sequence of smooth strictly convex closed curves
$X_j$ such that
\[
 X_j\longrightarrow X_* \quad\text{in } C^\infty,\qquad
 L(X_j)=L(X_*)=2\pi,\qquad A(X_j)=A(X_*)\quad(j\ge1).
\]
The solution starting from $X_*$ shrinks to a point in finite time,
whereas each solution starting from $X_j$ converges smoothly to a
circle of positive radius as $t\to\infty$. All these initial curves
can be chosen symmetric with respect to both coordinate axes.
\end{theorem}

\begin{remark}
Among curves of length $2\pi$ and area $A(X_*)$ symmetric with
respect to both coordinate axes, let $\UU_*$ consist of those whose
solutions converge to circles of positive radius. In the relative
$C^\infty$ topology, Theorem~\ref{thm:same} gives
$X_*\in\partial\UU_*$. By Proposition~\ref{prop:area}, $\UU_*$
is relatively open. Thus the two limiting behaviors in
Theorem~\ref{thm:same} cannot be interchanged.
\end{remark}

We establish the estimates needed for continuation and smooth
convergence in Section~\ref{sec:est}. In Section~\ref{sec:alt} we prove
Theorems~\ref{thm:alternative} and~\ref{thm:criteria}.
Section~\ref{sec:shrink} is devoted to the construction of the
homothetically shrinking solutions. We prove Theorem~\ref{thm:same}
in Section~\ref{sec:data} by varying the initial curve while keeping
its length and area fixed.

\section{Evolution equations and a priori estimates}\label{sec:est}

We write $s$ for arc length. Let $\nu(\theta)=(\cos\theta,\sin\theta)$ be the outward unit normal
and $\tau=\nu_\theta$ the unit tangent, where
$\theta\in\Sone=\R/(2\pi\mathbb Z)$. In the normal angle
parametrization the support function $h=\ip{X}{\nu}$ determines the
curve by
\begin{equation}\label{reconstruction}
 X=h\nu+h_\theta\tau,\qquad
 \rho=h+h_{\theta\theta},\qquad ds=\rho\da .
\end{equation}
Conversely, every smooth $2\pi$-periodic function $h$ with
$h+h_{\theta\theta}>0$ is the support function of a smooth strictly
convex closed curve. Indeed, $X_\theta=\rho\tau$, so for each
$\phi$ the function $\ip{X(\theta)}{\nu(\phi)}$ has derivative
$\rho(\theta)\sin(\phi-\theta)$ and attains its maximum only at
$\theta=\phi$ modulo $2\pi$. In these coordinates
\begin{equation}\label{LA}
 L=\int_0^{2\pi}h\da,\qquad
 A=\frac12\int_0^{2\pi}h\rho\da
  =\frac12\int_0^{2\pi}(h^2-h_\theta^2)\da .
\end{equation}
We put
\[
 q=q(L,A)=\frac{2\pi}{L}+\frac{\lambda E}{2AL}
          =\frac{1+\lambda(I-1)}{R},\qquad V=\kappa-q .
\]
The tangential velocity makes no contribution to the evolution of
$h$ at fixed $\theta$. Thus the equation for $h$ is
\begin{equation}\label{support}
 h_t=-\frac{1}{h+h_{\theta\theta}}+q(L,A).
\end{equation}

\begin{lemma}\label{lem:local}
For every smooth strictly convex closed initial curve, \eqref{flow}
has a unique smooth solution for a short time. If a solution is smooth
and strictly convex on $[0,S]$, then solutions starting sufficiently
close to it in $C^\infty$ exist on $[0,S]$ and depend continuously on
the initial data in the $C^\infty$ topology.
\end{lemma}

\begin{proof}
We give the details concerning the nonlocal term. Denote the
right-hand side of \eqref{support} by $F(h)$. For $0<\alpha<1$ this is a
smooth map from the open subset $h+h_{\theta\theta}>0$ of
$C^{2+\alpha}(\Sone)$ into $C^\alpha(\Sone)$. By \eqref{LA},
\[
 DF(h)w=\rho^{-2}(w_{\theta\theta}+w)+K_hw,\qquad
 K_hw=q_L\int_0^{2\pi}w\da+q_A\int_0^{2\pi}\rho w\da .
\]
In particular $K_hw$ involves no derivatives of $w$.

On a fixed time interval $[0,S]$ consider the map
\[
 h\longmapsto \bigl(h_t-F(h),h(\cdot,0)\bigr)
\]
from the corresponding open set in $C^{2+\alpha,1+\alpha/2}$ into
$C^{\alpha,\alpha/2}\times C^{2+\alpha}(\Sone)$. Its derivative at a
smooth strictly convex family is an isomorphism. Indeed, replace $K_h$
by $\xi K_h$, $0\le\xi\le1$, in the linearized equation with
right-hand side $f$. At a maximum of $w$ or $-w$ we use
$\norm{K_hw(\cdot,t)}_\infty\le C\norm{w(\cdot,t)}_\infty$.
Thus $M(t)=\norm{w(\cdot,t)}_\infty$ satisfies
$D^+M(t)\le CM(t)+\norm{f(\cdot,t)}_\infty$, where $D^+$ denotes
the upper right Dini derivative. Gronwall's inequality bounds
$\norm w_\infty$ by $C(\norm{w(\cdot,0)}_\infty+\norm f_\infty)$.
The $C^{\alpha,\alpha/2}$ norm of $K_hw$ is bounded by a constant
times the same norm of $w$. Interpolation and the linear parabolic
Schauder estimate therefore give
\[
 \norm w_{C^{2+\alpha,1+\alpha/2}}
 \le C\bigl(\norm f_{C^{\alpha,\alpha/2}}+
               \norm{w(\cdot,0)}_{C^{2+\alpha}}\bigr)
\]
uniformly in $\xi$. Solvability at $\xi=0$ and the method of
continuity prove the assertion. We use the standard linear theory
as in \cite{Lieberman}.

For the initial support function $h_0$ take
$\bar h=h_0+tF(h_0)$, with $S$ small enough that
$\bar h+\bar h_{\theta\theta}>0$. Its residual
$f=\bar h_t-F(\bar h)$ vanishes at $t=0$. If $\chi$ is smooth,
zero on $[0,1]$ and one on $[2,\infty)$, then
$(1-\chi(t/\varepsilon))f$ is $O(\varepsilon)$ in the uniform norm
and its first derivatives in space and time are uniformly bounded.
By interpolation, $\chi(t/\varepsilon)f\to f$ in $C^{\alpha,\alpha/2}$
as $\varepsilon\downarrow0$.
The inverse function theorem at $\bar h$ with data
$(\chi(t/\varepsilon)f,h_0)$ now gives a solution of \eqref{support}
on $[0,\varepsilon]$.

For two solutions, the difference of the local terms is
$(w_{\theta\theta}+w)/(\rho_1\rho_2)$, where $w=h_1-h_2$. The
difference of the nonlocal terms is bounded by $C\norm{w(\cdot,t)}_\infty$
by integrating $K_h w$ along the segment between $h_1$ and $h_2$.
The preceding maximum principle estimate gives uniqueness.

Spatial difference quotients of $h$ satisfy linear parabolic
equations with leading coefficient
$1/(\rho(\theta,t)\rho(\theta+\delta,t))$ for a shift $\delta$,
since $q$ cancels. Successive applications of the Schauder estimates
give all spatial derivatives up to the initial time for smooth data.
The equation then gives all time derivatives. At a smooth solution
on $[0,S]$ the inverse function theorem gives continuous dependence
in $C^{2+\alpha,1+\alpha/2}$ on that interval. The same estimates
and \eqref{support} give continuous dependence in all higher norms
for smooth data.

Finally, at fixed $\theta$ the reconstructed curve has velocity
$h_t\nu+h_{t\theta}\tau$. Given the normal angle $\theta_0$ of each
initial point, solve the ordinary differential equation
\[
 \theta_t=-\frac{h_{t\theta}}{\rho}(\theta,t),\qquad
 \theta(0)=\theta_0.
\]
Since $X_\theta=\rho\tau$, this reparametrization removes the tangential
velocity and gives \eqref{flow} with the prescribed initial parametrization.
Uniqueness follows from uniqueness of the support function and of this
ordinary differential equation.
\end{proof}

Let $[0,T)$ be the maximal interval on which the solution is
smooth and strictly convex. Under the normal velocity $VN$ one has
\[
 \partial_t ds=-\kappa V\ds,\qquad
 [\partial_t,\partial_s]=\kappa V\partial_s,\qquad
 \kappa_t=V_{ss}+\kappa^2 V=\kappa_{ss}+\kappa^2(\kappa-q).
\]
In particular, on any time interval on which $|q|\le Q$, the minimum
of the curvature is bounded below by the solution of $y'=-Qy^2$
with the same initial minimum. Strict convexity thus persists as
long as the evolution is smooth with positive area. At fixed normal
angle, differentiating \eqref{support} gives instead
\begin{equation}\label{angle}
 \kappa_t=\kappa^2(\kappa_{\theta\theta}+\kappa-q).
\end{equation}

Since $A'=-\int_X V\ds$ and $L'=-\int_X\kappa V\ds$, we obtain
\eqref{rates} and
\begin{equation}\label{length}
 L'=-\int_X\kappa^2\ds+\frac{4\pi^2}{L}
                 +\frac{\lambda\pi E}{AL}.
\end{equation}
Gage's inequality \cite{Gage}
\[
 \int_X\kappa^2\ds\ge\frac{\pi L}{A},
\]
with equality only for circles, yields
\begin{equation}\label{dissip}
 E'=-2L\left(\int_X\kappa^2\ds-\frac{4\pi^2}{L}\right)
 \le -\frac{2\pi}{A}E .
\end{equation}
Together with \eqref{rates} this implies
\begin{equation}\label{aux}
 \frac{d}{dt}\left(A+\frac{\lambda}{4\pi}E\right)
 =\frac{\lambda}{4\pi}\left(E'+\frac{2\pi}{A}E\right)
 \begin{cases}
 \le0 & \text{if }\lambda\ge0,\\
 \ge0 & \text{if }\lambda<0 .
 \end{cases}
\end{equation}

Dittberner \cite{Ditt} studied flows with inward speed $\kappa-q(t)$
and proved long-time existence under assumptions including $q(t)\ge0$.
In \eqref{flow} the sign of $q$ depends on $\lambda$ and $I$.
The following estimates require only a positive lower bound for the area
and an upper bound for the length.

\begin{lemma}\label{lem:est}
Suppose that on $[0,T)$ there are constants $a_0,\ell_0>0$ such that
\begin{equation}\label{bounds}
 A(t)\ge a_0,\qquad L(t)\le\ell_0 .
\end{equation}
Then the curvature and all its arc length derivatives are uniformly
bounded and $T=\infty$.
\end{lemma}

\begin{proof}
The isoperimetric inequality bounds $L$ from below and $A$ from
above, so $|q|\le Q$ for some constant $Q$. The inradius also has a
positive lower bound. To see this, take a diameter of length $D$ and
let $w$ be the width perpendicular to it. Then $A\le Dw$ and
$2D\le L$. A triangle with this diameter as base and a point on the
curve as its third vertex can be chosen with altitude at least $w/2$.
Its perimeter is at most $3D$, so its inradius is at least
$w/6\ge a_0/(3\ell_0)$.

Choose $b>0$ so that the domain contains a disk of radius $4b$ at
every time. At any time $t_0<T$ take the center of such a disk as
origin, keeping this origin fixed for the ensuing estimate. The
solution of $r'=-1/r-Q$, $r(t_0)=4b$, stays above $2b$ for a time
$\delta>0$ independent of $t_0$. Since
\[
 (h-r)_t=\frac{(h-r)_{\theta\theta}+h-r}{r\rho}+q+Q,
\]
comparison gives $2b\le h\le\ell_0/2$ for $t_0\le t\le t_0+\delta$,
$t<T$. The upper bound follows from the diameter bound.

Following Tso \cite{Tso}, consider $Z=\kappa/(h-b)$. At a spatial
maximum of $Z$ we have $\kappa_{\theta\theta}\le Z h_{\theta\theta}$.
Using \eqref{support}, \eqref{angle} and
$h_{\theta\theta}=1/\kappa-h$, we find at this point that
\begin{align*}
 Z_t
 &\le 2Z^2-b(h-b)Z^3-q\left((h-b)Z^2+\frac{Z}{h-b}\right)\\
 &\le C(Z+Z^2)-b^2 Z^3 .
\end{align*}
For $Z$ sufficiently large the last expression is at most
$-b^2Z^3/2$. Comparison with the corresponding scalar equation
bounds $\max Z$ at $t_0+\delta/2$, if this time is less than $T$,
independently of $\max Z(\cdot,t_0)$. Taking $t_0=t-\delta/2$
for $t\ge\delta/2$ and using the initial maximum for earlier times
gives a uniform upper bound for $\kappa$.

For completeness, put $u_j=\partial_s^j\kappa$ and
$\mathcal P=\partial_t-\partial_s^2$ in the parametrization with velocity $VN$.
Suppose that $u_0,\ldots,u_{j-1}$ are bounded, where $j\ge1$.
Commuting $\partial_t$ with $\partial_s$ gives
\[
 \mathcal P u_j=\partial_s^j(\kappa^2 V)
       +\sum_{i=0}^{j-1}\partial_s^i(\kappa V u_{j-i}).
\]
Since $q$ is independent of $s$, the right hand side is bounded by
$C(1+|u_j|)$ in absolute value. Consequently
\[
 \mathcal P(u_j^2)\le-2u_{j+1}^2+C(1+u_j^2),\qquad
 \mathcal P(u_{j-1}^2)\le-2u_j^2+C .
\]
For $0\le t-t_0\le1$ and $B$ sufficiently large, it follows that
$\mathcal P((t-t_0)u_j^2+B u_{j-1}^2)\le C_B$. This bounds $|u_j|$
at $t_0+1<T$ independently of $t_0$. On the first unit interval one
uses the inequality for $u_j^2$ and its initial bound. Induction
proves the derivative estimates.

If $T<\infty$, the lower bound for the minimum curvature obtained
above is uniform up to $T$. Thus $\partial_\theta=\kappa^{-1}\partial_s$
gives uniform bounds for all normal angle derivatives of $\kappa$.
By \eqref{support}, $h_t$ and all its spatial derivatives are bounded
with respect to a fixed origin. Hence $h$ has a smooth limit at $T$
with positive radius of curvature and positive area. Lemma~\ref{lem:local}
extends the support function past $T$. The ordinary differential
equation used to remove the tangential velocity then extends smoothly
as well, contradicting maximality.
\end{proof}

\begin{proposition}\label{prop:circle}
Under \eqref{bounds} the evolving curve converges exponentially in
every $C^m$ norm to a fixed circle of positive radius.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:est} the solution exists for all time. Since $A$ is
bounded above, \eqref{dissip} gives $E(t)\le E(0)e^{-\sigma t}$ for
some $\sigma>0$. By \eqref{rates} and \eqref{bounds}, $A(t)$ tends
exponentially to a limit $A_\infty\ge a_0$, and
$R(t)\to R_\infty=\sqrt{A_\infty/\pi}$ at the same rate.

To estimate the normal speed, put
\[
 J(t)=\int_X(\kappa-1/R)^2\ds=\int_X\kappa^2\ds-\frac{4\pi^2}{L}.
\]
By \eqref{rates} and the positive lower bound for $L$,
$\int_t^\infty J(u)\,du\le C E(t)$. Moreover,
\[
 J'=\int_X\bigl(2\kappa\kappa_{ss}+\kappa^3 V\bigr)\ds
          +\frac{4\pi^2 L'}{L^2}
\]
is bounded by Lemma~\ref{lem:est} and \eqref{length}.
Taking $\delta=e^{-\sigma t/2}$, we obtain
\[
 J(t)\le\frac1\delta\int_t^{t+\delta}J(u)\,du+C\delta
 \le C\left(\frac{e^{-\sigma t}}{\delta}+\delta\right)
 \le C e^{-\sigma t/2}.
\]
The function $\kappa-1/R$ has zero integral with respect to arc length.
Integrating the derivative of its square from one of its zeros gives
\[
 \norm{\kappa-1/R}_\infty^2
 \le 2 J(t)^{1/2}\left(\int_X\kappa_s^2\ds\right)^{1/2}
 \le C J(t)^{1/2}.
\]
Thus $\kappa-1/R$ tends to zero exponentially. In particular,
$\kappa$ is bounded away from zero. Since
$\partial_\theta=\kappa^{-1}\partial_s$, Lemma~\ref{lem:est}
bounds all normal angle derivatives of $\kappa$ uniformly.
Interpolation gives exponential decay of $\kappa-1/R$ in every $C^m$
norm.

As $q-1/R=\lambda E/(2AL)$, it follows from \eqref{support} that
$h_t$ decays exponentially in every $C^m$ norm. With respect to a
fixed origin, $h$ therefore converges exponentially to a function
$h_\infty$ satisfying $h_\infty+h_\infty''=R_\infty$. Hence
$h_\infty=R_\infty+p_\infty\cdot\nu$ for some $p_\infty\in\R^2$.
By \eqref{reconstruction} the limiting circle is
$p_\infty+R_\infty\nu$.
\end{proof}

\section{Convergence and finite-time extinction}\label{sec:alt}

We first determine when the estimates of Section~\ref{sec:est} apply.
If $\lambda\ge0$, then \eqref{rates} and \eqref{aux} give
\[
 A(0)\le A(t)\le A(0)+\frac{\lambda}{4\pi}E(0),\qquad
 L^2(t)\le L^2(0)+\lambda E(0).
\]
Proposition~\ref{prop:circle} proves
Theorem~\ref{thm:alternative}\,\textup{(i)}.

Suppose henceforth that $\lambda=-\beta<0$. Both $A$ and $L$ are
nonincreasing, by \eqref{rates}, \eqref{length} and the
Cauchy--Schwarz inequality. By \eqref{aux}, the quantity
\begin{equation}\label{lower}
 A-\frac{\beta}{4\pi}E=A\bigl[1-\beta(I-1)\bigr]
\end{equation}
is nondecreasing.
If $I(t_0)<1+1/\beta$ at some $t_0<T$, then $A$ is bounded below
by a positive constant. If $I(t_0)=1+1/\beta$, the curve at $t_0$
is not a circle. Strict inequality in \eqref{dissip} shows that the
derivative of the quantity in \eqref{lower} is positive at $t_0$,
so the strict case applies a little later. Proposition~\ref{prop:circle} now proves
Theorem~\ref{thm:criteria}\,\textup{(i)}.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:alternative}]
If the condition $I\le1+1/\beta$ is never met, then
\[
 A'=-2\pi\beta(I-1)<-2\pi,\qquad
 q=\frac{1-\beta(I-1)}{R}<0 .
\]
Consequently $T\le A(0)/(2\pi)$. Since $L$ is bounded above,
Lemma~\ref{lem:est} implies $A(t)\to0$ as $t\uparrow T$.
The enclosed convex sets are nested because $V>0$. Moreover, the
minimum principle for the curvature gives
$\kappa(\cdot,t)\ge k_0:=\min\kappa(\cdot,0)>0$.

Fix $t<T$ and choose coordinates so that a diameter has endpoints
$(0,0)$ and $(D,0)$. The lines $x=0$ and $x=D$ are supporting lines.
By strict convexity the upper and lower arcs are graphs $y=u(x)$
and $y=v(x)$ on $(0,D)$, continuous at the endpoints. The curvature
bound gives
\[
 -u''\ge k_0(1+u'^2)^{3/2}\ge k_0,\qquad
 v''\ge k_0(1+v'^2)^{3/2}\ge k_0.
\]
Since $u-v$ vanishes at both endpoints, concavity of
$u-v-k_0x(D-x)$ implies $u-v\ge k_0x(D-x)$. Hence
\[
 A(t)\ge k_0\int_0^D x(D-x)\,dx=\frac{k_0D^3}{6}.
\]
The diameter tends to zero. Nestedness now gives convergence to a
single point.
\end{proof}

We now turn to the extinction criterion. Y.~Yang and Zhang \cite{YZ}
used the monotonicity of entropy along two anisotropic area-preserving
flows to prove the curvature entropy inequality and the log-Minkowski
inequality. For \eqref{flow} the enclosed area varies. To see how
the correction term in \eqref{entropy} arises, we first differentiate
the logarithmic term.

Writing $\av{f}=(2\pi)^{-1}\int_0^{2\pi}f\da$, we have
$\frac{d}{dt}\av{\log(\rho/R)}=\av{\kappa\rho_t}-R'/R$. To replace
$\kappa$ by $V=\kappa-q$ in the integral, we need the additional
term $(1/R-q)R'$. Since $1-qR=\beta(I-1)$, this term occurs in
the derivative of $\beta(I-1-\log I)/2$. This accounts for the
choice of \eqref{entropy}.

\begin{proposition}\label{prop:entropy}
For $\lambda=-\beta<0$, let $\eta=\beta(I-1)$ and
$W=V-(\pi\eta/A)h$. Along \eqref{flow},
\[
 \frac{d}{dt}\HH=\av{W_\theta^2-W^2}\ge0 .
\]
Equality holds at a given time if and only if $W$ is a linear
combination of $\cos\theta$ and $\sin\theta$ at that time.
\end{proposition}

\begin{proof}
Introduce the symmetric bilinear form
\[
 B(f,g)=\av{fg-f_\theta g_\theta}.
\]
By \eqref{LA} and integration by parts,
$B(h,h)=A/\pi$ and $B(V,h)=\av{V\rho}=1-qR=\eta$. In particular
$B(W,h)=0$. Using $I'/I=2R'/R-A'/A$, $R'=\av{\rho_t}$ and
$A'=-2\pi\eta$, we obtain
\begin{align*}
 \frac{d}{dt}\HH
 &=\av{\kappa\rho_t}-(1-\eta)\frac{R'}R-\frac{\eta A'}{2A}\\
 &=\av{V\rho_t}+\frac{\pi\eta^2}{A}
 =-B(V,V)+\frac{B(V,h)^2}{B(h,h)}
 =-B(W,W).
\end{align*}
Here we used $\rho_t=-V-V_{\theta\theta}$ in the last line.

Set $d=\av{W}/R$ and $f=W-dh$. As $\av{h}=R$, we have
$\av{f}=0$. Wirtinger's inequality and $B(W,h)=0$ give
\[
 0\ge B(f,f)=B(W,W)+d^2\frac{A}{\pi}.
\]
Thus $-B(W,W)\ge0$. If $B(W,W)=0$, then $d=0$ and equality holds
in Wirtinger's inequality. Hence $W=f$ is a linear combination of
$\cos\theta$ and $\sin\theta$. The converse is immediate.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:criteria}]
If the solution converges to a circle of positive radius,
$\HH(X(t))\to0$. If also $\HH(X_0)\ge0$, then
Proposition~\ref{prop:entropy} implies that $\HH$ vanishes identically.
In this case $V=(\pi\eta/A)h+b(t)\cdot\nu$ for some $b(t)\in\R^2$.
Averaging $h_t=-V$ gives $R'/R=-\pi\eta/A=A'/(2A)$, so $I$ is
constant. Its limit is one, and therefore $X_0$ is a circle.
This proves part~\textup{(ii)} by Theorem~\ref{thm:alternative}.

Consider now an ellipse centered at the origin with semiaxes $a$ and $1$,
$a\ge1$.
Its support function satisfies
$h^2=a^2\cos^2\theta+\sin^2\theta$ and $\rho=a^2/h^3\ge1/a$.
Since $R\le a$, $L\ge4a$ and $A=\pi a$, we have
\[
 \HH\ge-2\log a+\frac{\beta}{2}(I-1-\log I),\qquad
 I\ge\frac{4a}{\pi^2}.
\]
Thus $\HH\to\infty$ as $a\to\infty$. On the other hand $I\to1$
as $a\downarrow1$. Both $I$ and $\HH$ are invariant under dilations
and continuous in the initial support function. Thus $I<1+1/\beta$
and $\HH>0$ define nonempty open sets
on which the two alternatives hold, respectively.
\end{proof}

\section{Homothetically shrinking solutions}\label{sec:shrink}

Fix $\lambda=-\beta<0$. The equality case in
Proposition~\ref{prop:entropy} suggests looking for homothetically
shrinking solutions. Indeed, at a noncircular curve equality gives
$V=ah+b\cdot\nu$ with $a=\pi\eta/A>0$ and $b\in\R^2$.
Taking $-b/a$ as the new origin gives $\tilde h=h+b\cdot\nu/a$ and
$V=a\tilde h$. Since $\kappa$ and $q$ are homogeneous of degree $-1$
under dilations, a dilation by $\sqrt a$ gives $V=h$, where $V$ and
$h$ now refer to the transformed curve.

We therefore seek a solution with support function
$\sqrt{1-2t}\,h(\theta)$ for $0\le t<1/2$.
Substitution in \eqref{support} gives
\begin{equation}\label{profile}
 h=\kappa+c,\qquad c=\frac{\beta E}{2AL}-\frac{2\pi}{L},
\end{equation}
where all quantities refer to the initial curve. Writing $v=h-c$
leads to the equation
\begin{equation}\label{ode}
 v''+v=\frac1v-c,\qquad v>0 ,
\end{equation}
where the independent variable is the normal angle $\theta$.
For fixed $c$, the first equation in \eqref{profile} is the planar
self-shrinker equation with a constant term studied by Chang
\cite{Chang}, whose parameter with respect to the inward normal is
$-c$. Chang constructed noncircular, centrally symmetric embedded
solutions for $0<c<2/\sqrt3$. Milman \cite{Milman} showed that this
is precisely the range for which the curvature of a noncircular embedded
solution has least period $\pi$ in the normal angle.

Conversely, a positive, nonconstant, $\pi$-periodic solution of
\eqref{ode} gives a centrally symmetric strictly convex closed curve
with support function $h=v+c$, since $h+h''=1/v$. Its area satisfies
\begin{equation}\label{profilearea}
 2A=\int_X h\ds=2\pi+cL .
\end{equation}
Hence the second equation in \eqref{profile} is equivalent to
\begin{equation}\label{constraint}
 \beta=\frac{4A^2}{E}.
\end{equation}
Thus the parameter prescribed in Theorem~\ref{thm:shrink} is
$\beta$, whereas $c$ is determined by the curve. We fix the period
at $\pi$ and vary the ratio of the maximum to the minimum of $v$ to
show that the right-hand side of \eqref{constraint} takes every
positive value. Cernomazov \cite{Cernomazov} also used the ratio of
the extreme values of the curvature to study the period for the
opposite sign of the constant term.

A first integral of \eqref{ode} is
\[
 \frac12(v')^2+U_c(v)=H,\qquad
 U_c(v)=\frac12v^2+cv-\log v .
\]
The potential $U_c$ is strictly convex and tends to infinity at
both ends of $(0,\infty)$. Let $m$ and $M=rm$ be the two turning
points, with $r>1$. The identity $U_c(m)=U_c(M)$ gives
\begin{equation}\label{cformula}
 c=c(r,m)=\frac{\log r}{(r-1)m}-\frac{r+1}{2}m .
\end{equation}
For any $r>1$ and $m>0$ this value of $c$ gives a periodic solution
oscillating between $m$ and $rm$. Integrating between the two turning points and substituting $v=mx$
in the first integral, we obtain the least period
\begin{equation}\label{period}
 P_r(m)=\sqrt2\,m\int_1^r
 \frac{dx}{\sqrt{B_r(x)+\tfrac12 m^2(x-1)(r-x)}} ,
 \qquad
 B_r(x)=\log x-\frac{x-1}{r-1}\log r .
\end{equation}

\begin{lemma}\label{lem:period}
For every $r>1$ there is a unique $m=m(r)>0$ for which $P_r(m)=\pi$.
Moreover, $m(r)$ is continuous and $c(r):=c(r,m(r))>0$.
\end{lemma}

\begin{proof}
Strict concavity of the logarithm gives $B_r(x)>0$ for $1<x<r$.
Thus the integrand in \eqref{period}, including the factor $m$,
is strictly increasing in $m$. It is bounded above, including the
factor $\sqrt2$, by $2/\sqrt{(x-1)(r-x)}$. By dominated convergence,
$P_r(m)$ tends to $0$ as $m\downarrow0$ and to $2\pi$ as
$m\to\infty$. The substitution $x=1+(r-1)y$ gives an integrable
majorant $2/\sqrt{y(1-y)}$ independent of $r$ and $m$. Thus $P_r(m)$
is jointly continuous. Existence, uniqueness and continuity of $m(r)$
follow.

For this choice of $m$, the curve with support function $h=v+c$
has curvature $\kappa=v$ and is not a circle. By \eqref{LA},
\[
 L=\int_X h\kappa\ds=\int_X\kappa^2\ds+2\pi c.
\]
Using \eqref{profilearea} and the strict inequality in Gage's estimate,
we obtain
\[
 0<A\int_X\kappa^2\ds-\pi L
   =(A-\pi)L-2\pi cA=\frac{c}{2}E .
\]
Since $E>0$, this proves $c>0$.
\end{proof}

Let $v_r$ denote the solution in Lemma~\ref{lem:period} with $v_r(0)=rm(r)$ and $v_r'(0)=0$,
and let $L(r),A(r),E(r)$ refer to the curve with support function
$h_r=v_r+c(r)$. These quantities are continuous in $r$ by continuous
dependence for \eqref{ode}.

\begin{lemma}\label{lem:ends}
As $r\downarrow1$, $h_r\to\sqrt3$ smoothly. As $r\to\infty$,
$c(r)\to0$ and $L(r)\to\infty$.
\end{lemma}

\begin{proof}
The error formula for linear interpolation of the logarithm gives
\[
 \frac1{2r^2}\le\frac{B_r(x)}{(x-1)(r-x)}\le\frac12
 \qquad(1<x<r).
\]
By \eqref{period},
\[
 \frac{2\pi m}{\sqrt{1+m^2}}
 \le P_r(m)\le\frac{2\pi m}{\sqrt{r^{-2}+m^2}} .
\]
It follows that $1/(\sqrt3\,r)\le m(r)\le1/\sqrt3$. As $r\downarrow1$,
both turning points tend to $1/\sqrt3$, and \eqref{cformula} gives
$c(r)\to2/\sqrt3$. Smooth convergence now follows from \eqref{ode}.

Next let $r\to\infty$ and write $m=m(r)$, $M=rm$ and $c=c(r)$.
By the first integral and the identity $P_r(m)=\pi$,
\[
 \frac{\pi}{2}=\int_m^M\frac{dv}{\sqrt{F(v)}},\qquad
 F(v)=G(v)-2\log(M/v),\qquad G(v)=(M+c)^2-(v+c)^2 .
\]
Since $F(m)=F(M)=0$ and $F''\le-2$, we have $F(v)\ge(v-m)(M-v)$.
Also $G(v)\ge(M+c)(M-v)$ since $c>0$. For $m<v<M$,
\[
 0\le \frac1{\sqrt F}-\frac1{\sqrt G}
 =\frac{2\log(M/v)}{\sqrt F\sqrt G(\sqrt F+\sqrt G)}
 \le\frac{2\log(M/v)}{G\sqrt F} .
\]
Integrating, making the substitution $v=m+(M-m)x$ and using
$v/M\ge x$, we obtain
\begin{align*}
 \frac{m+c}{M+c}
 &\le\arcsin\frac{m+c}{M+c}
 =\frac{\pi}{2}-\int_m^M\frac{dv}{\sqrt{G(v)}}\\
 &\le\frac{2}{(M-m)(M+c)}
 \int_0^1\frac{-\log x}{\sqrt{x}(1-x)^{3/2}}\,dx .
\end{align*}
The last integral is finite since $-\log x\sim1-x$ as $x\uparrow1$.
Thus $(M-m)(m+c)$ is bounded. By \eqref{cformula},
\[
 \log r=(M-m)(m+c)+\tfrac12(M-m)^2 .
\]
It follows that $M-m\to\infty$ and hence $m+c\to0$. In particular,
$c\to0$. By central symmetry the width in the direction $\theta=0$
is $2(M+c)$, so $L(r)\ge4(M+c)\to\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:shrink}]
Since $E(r)>0$ for $r>1$, the function
$\mathcal B(r)=4A(r)^2/E(r)$ is continuous on $(1,\infty)$.
As $r\downarrow1$, Lemma~\ref{lem:ends} gives
$A(r)\to3\pi$ and $E(r)\to0$, so $\mathcal B(r)\to\infty$.
As $r\to\infty$, \eqref{profilearea} yields
\[
 \frac{2A(r)}{L(r)}=c(r)+\frac{2\pi}{L(r)}\longrightarrow0,\qquad
 \frac{E(r)}{L(r)^2}=1-\frac{4\pi A(r)}{L(r)^2}\longrightarrow1 .
\]
Thus $\mathcal B(r)\to0$. Choose $r$ with $\mathcal B(r)=\beta$.
Then \eqref{constraint} holds and $\sqrt{1-2t}\,h_r$ solves
\eqref{support} on $[0,1/2)$. Reparametrizing as in the proof of
Lemma~\ref{lem:local} gives the desired homothetically shrinking
solution of \eqref{flow}.
\end{proof}

\section{Initial curves with the same length and area}\label{sec:data}

Fix $\lambda=-\beta<0$. We identify a smooth strictly convex curve
with its support function and give the space of such functions the
$C^\infty$ topology. Let $\UU$ consist of the initial curves giving
rise to solutions which converge to circles of positive radius, and
let $\EE$ consist of those which shrink to points in finite time.
By Theorem~\ref{thm:alternative} these sets are complementary. Both
are invariant under rigid motions and dilations. Indeed, if $X$ solves
\eqref{flow}, so does $aX(\cdot,t/a^2)$ for $a>0$.

For an initial curve $X_0$ define
\[
 A_\infty(X_0)=\lim_{t\uparrow T} A(t),
\]
where $T$ may be infinite. This limit exists by monotonicity and
vanishes precisely on $\EE$.

\begin{proposition}\label{prop:area}
The limiting area $A_\infty$ depends continuously on the initial
curve. In particular, $\UU$ is open and $\EE$ is closed.
\end{proposition}

\begin{proof}
In either alternative of Theorem~\ref{thm:alternative}, $E(t)\to0$
as $t\uparrow T$. In the case of extinction this follows, for example,
from $L\le\pi\diam X$, which is obtained by integrating
$h(\theta)+h(\theta+\pi)\le\diam X$ over $[0,\pi]$. Hence
\eqref{lower} and the monotonicity of $A$ imply
\[
 A(t)-\frac{\beta}{4\pi}E(t)\le A_\infty(X_0)\le A(t)
 \qquad (t<T).
\]
Choose a finite $t<T$ for which the two bounds are as close as
desired. By Lemma~\ref{lem:local}, solutions with initial curves
sufficiently close to $X_0$ exist up to this time and both bounds
depend continuously on the initial curve. This proves continuity,
and $\UU=\{A_\infty>0\}$ is open.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:same}]
In view of Proposition~\ref{prop:area}, it suffices to join a curve in
$\UU$ to one in $\EE$ by a continuous path of curves with the same
length and area, all symmetric with respect to both coordinate axes.

Normalize the length to be $2\pi$. By symmetry the support function
has the form $h=1+f$, where $f$ is even, $\pi$-periodic and of mean
zero. By \eqref{LA},
\[
 Q(f):=\av{f_\theta^2-f^2}=1-\frac{A}{\pi}=1-\frac1I .
\]
Wirtinger's inequality and its equality case show that $Q$ is
positive definite on this space of functions. For $0<d\le Q(f)$, put
\[
 P_d h=1+\sqrt{d/Q(f)}\,f .
\]
Being a convex combination of $h$ and the support function of the
unit circle, $P_d h$ is again the support function of a smooth strictly
convex curve with the same symmetries. Its length is $2\pi$ and its
area is $\pi(1-d)$. For fixed $d$, the map $P_d$ is continuous in the
$C^\infty$ topology on its domain.

By Theorem~\ref{thm:criteria}, a sufficiently elongated ellipse
belongs to $\EE$. Choose such an ellipse with the prescribed length
and symmetries, and denote its support function by $1+f_0$. Since
$\EE$ is closed and the unit circle belongs to $\UU$, there is a first
curve on the path $1+u f_0$, $0\le u\le1$, which belongs to $\EE$.
Write $h=1+f$ for its support function and set $d=Q(f)>0$. For every
$0<e<d$, the curve $P_e h$ precedes $h$ on this path and hence
belongs to $\UU$.

Starting from $h$, we now deform the curve so as to make
$\int_X\kappa^2\ds$ arbitrarily large while keeping both length and
area fixed. Choose an even integer $n$ so large that
\[
 g(\theta)=\sqrt{\frac{2d}{n^2-1}}\cos n\theta
\]
is linearly independent of $f$ and $1+g(0)+g''(0)<0$. Then $Q(g)=d$.
Set
\[
 f_u=(1-u)f+ug,\qquad h_u=1+\sqrt{d/Q(f_u)}\,f_u,\qquad 0\le u\le1 .
\]
Since $Q(f_u)>0$, the function $h_u$ is smooth in $(u,\theta)$.
Let $u_0\in(0,1)$ be the first value of $u$ for which the minimum of
$\rho_u=h_u+h_u''$ is zero. For $0\le u<u_0$ the curve with support
function $h_u$ has length $2\pi$ and area $\pi(1-d)$. At a zero
$\theta_0$ of $\rho_{u_0}$ we have $\rho_{u_0}'(\theta_0)=0$. Thus in
a neighborhood of $\theta_0$,
\[
 0<\rho_u(\theta)\le \norm{\rho_u-\rho_{u_0}}_\infty+C|\theta-\theta_0|^2
 \qquad (u<u_0).
\]
It follows that $\int_X\kappa^2\ds=\int_0^{2\pi}\rho_u^{-1}\da
\to\infty$ as $u\uparrow u_0$. For the solutions starting from these
curves, \eqref{rates} shows that $A'(0)$ is fixed while
$E'(0)\to-\infty$. Since $I=1+E/(4\pi A)$, we can choose a curve
$Y$ on this path for which $I'(0)<0$.

If $Y\in\UU$, the path from $h$ to $Y$ has the required properties.
Suppose then that $Y\in\EE$. Evolve $Y$ by \eqref{flow} for a short
time $0\le t\le t_1$ on which $I(t)>1$ and $I$ is strictly decreasing.
Let $k(\cdot,t)$ be the support function of the curve dilated by the
factor $2\pi/L(t)$. Both symmetries are preserved by uniqueness for
\eqref{support}. The solution starting at any time in this interval
still shrinks to a point in finite time. Hence $k(\cdot,t)\in\EE$ by
invariance under dilations. Append this path to the one from $h$ to
$Y$ and put
\[
 e=1-1/I(t_1)\in(0,d).
\]
Since $I$ is invariant under dilations, every support function $p$
on the resulting path satisfies $Q(p-1)\ge e$. Applying $P_e$ to the
entire path gives a continuous path of curves of length $2\pi$ and
area $\pi(1-e)$ from $P_e h\in\UU$ to
$P_e k(\cdot,t_1)=k(\cdot,t_1)\in\EE$.

In either case, reversing the path if necessary, we obtain a path
$X(u)$, $0\le u\le1$, with $X(0)\in\UU$ and $X(1)\in\EE$.
By Proposition~\ref{prop:area}, the set $\{u:X(u)\in\EE\}$ has a least
element $u_*>0$. Take $0\le u_j<u_*$ with $u_j\uparrow u_*$. Then
$X_j=X(u_j)\in\UU$ and, by \eqref{reconstruction}, $X_j$ converges
smoothly to $X_*=X(u_*)\in\EE$.
\end{proof}

Although all the initial curves $X_j$ in Theorem~\ref{thm:same}
enclose the same positive area, Proposition~\ref{prop:area} shows that
the radii $\sqrt{A_\infty(X_j)/\pi}$ of the limiting circles tend to
zero as $j\to\infty$.

\section*{AI usage}
ChatGPT was used in this work to assist with refining some of the mathematical arguments and improving the exposition. The authors take full responsibility for all mathematical results and the contents of this manuscript.

\end{document}